\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr,listings}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newcommand{\eps}{\varepsilon}\newcommand{\A}{\mathsf A}\newcommand{\B}{\mathsf B}

\title{Exact ternary detection codes for one round of adjacent swaps on labelled even cycles}
\author{David H. Millner\\Independent researcher}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Consider a one-round permutation channel on the labelled cycle $C_{2m}$: a matching is chosen and the letters at its endpoints are exchanged simultaneously. Detection, rather than correction, requires that no two distinct codewords be connected by one such round. For every ternary composition $(a,b,c)$, $a+b+c=2m$, we prove that the maximum cardinality of a detecting code equals
\[
[x^ay^bz^c](x^2+xy+xz+y^2+yz+z^2)^m-\mathbf1_{\{a,b,c\}_{\rm multiset}=\{m,m,0\}}\qquad(m\ge2).
\]
Consequently the unrestricted ternary optimum is $6^m-3$. The proof starts with a cyclic local orientation rule. Its exceptional record fibres are repaired by weighted transports between the two alternating pair partitions. A new family of transports supplies every nonempty gap; a marked integer-box decomposition supplies the remaining demand. Uniform finite-state certificates control physical deletion costs and exclude mixed matching conflicts, after which Hall's theorem extracts an integral code. The finite-state calculations apply to all lengths; finite code enumerations are additional controls, not extrapolation. We also prove the exact finite optimum on labelled paths for every alphabet and record the previously established all-alphabet cyclic asymptotic capacity. The exact fixed-composition and unrestricted ternary cyclic and all-alphabet linear-path theorems are formalized in stock Lean~4.19.0, with only standard axioms used.
\end{abstract}

\section{Channel and main result}
Let the alphabet be $\{0,\ldots,q-1\}$, $q\ge2$. The sites of $C_{2m}$ are labelled by $\mathbb Z/(2m)$, with edges between successive sites. A permitted error chooses an arbitrary matching, including the empty matching, and exchanges the letters on its edges simultaneously. Equal-letter exchanges are allowed but leave the word unchanged. Write $w\sim v$ when a permitted round sends $w$ to $v$. The relation is symmetric, and a set $\mathcal C$ is detecting if $w,v\in\mathcal C$ and $w\sim v$ imply $w=v$. Detection does not require disjoint channel-output balls and makes no guarantee for two successive rounds or substitutions. In particular we do not identify cyclic rotations of a word. On a cycle, a radius-one displacement permutation need not be a matching of transpositions: a one-site rotation is a different operation. The channel in this paper is explicitly the matching channel.

For a composition $\nu=(n_0,\ldots,n_{q-1})$ let $D(2m,\nu)$ be the optimum and write $D_q(2m)$ for the optimum without a composition restriction. Put
\[
R_\nu=[z_0^{n_0}\cdots z_{q-1}^{n_{q-1}}]\left(\sum_{0\le i\le j<q}z_i z_j\right)^m.
\]
\begin{theorem}[Finite ternary optimum]\label{thm:main}
For integers $m\ge2$ and $a,b,c\ge0$ with $a+b+c=2m$,
\[
D(2m,(a,b,c))=R_{(a,b,c)}-\mathbf1_{\{a,b,c\}_{\rm multiset}=\{m,m,0\}}.
\]
For two sites treated as a single swappable pair, the optimum is $R_\nu$. In particular $D_3(2m)=6^m-3$ for $m\ge2$.
\end{theorem}
The total follows because distinct compositions cannot be joined by a matching: the coefficients sum to $6^m$, and the three distinct permutations of $(m,m,0)$ each contribute a deficit of one. The balanced binary loss is important: the pairing coefficient is not attained there. The proof below treats the proper positive interior $0<a,b,c<m$ and then handles every boundary composition. No assumption about the compatibility of earlier, composition-specific constructions enters the proof.

\section{Records, local orientation, and exceptional fibres}
Write a word as $x_0 y_0 x_1 y_1\cdots x_{m-1}y_{m-1}$ with cyclic subscripts. Its $\A$-record is the ordered list of bags $\{x_i,y_i\}$, and its $\B$-record the ordered list $\{y_i,x_{i+1}\}$. Two words sharing a record differ by a subset of the corresponding perfect matching. Thus each record is a clique, and there are exactly $R_\nu$ records on each side. In particular
\begin{equation}\label{eq:upper}
 D(2m,\nu)\le R_\nu.
\end{equation}

For ternary letters work modulo three. At cell $i$ define $\alpha_i=y_i-x_i$, $\beta_i=x_{i+1}-y_i$. We use the token names in Table~\ref{tab:tokens}. A word is \emph{good} if every token is uppercase. Equivalently a triple $(x_i,y_i,x_{i+1})$ is good if an adjacent pair is equal or the three letters have positive cyclic order. For fixed two-letter bag and third letter, there is exactly one good orientation: reversing an unequal adjacent pair toggles the test. This elementary fact holds irrespective of the cyclic seam.
\begin{table}[h]\centering
\begin{tabular}{c|rrrrrrrrr}\toprule
Token & $O$ & $U$ & $V$ & $P$ & $Q$ & $X$ & $r$ & $s$ & $f$\\\midrule
$(\alpha,\beta)$ & 00&10&20&01&02&11&12&21&22\\
Good? & yes&yes&yes&yes&yes&yes&no&no&no\\\bottomrule
\end{tabular}\caption{Increment alphabet, with arithmetic in $\mathbb Z/3\mathbb Z$.}\label{tab:tokens}\end{table}
A cyclic token string with sum of increments zero and a specified $x_0$ determines a unique labelled physical word. The two matching masks $h_i$ on $\A$ and $g_i$ on $\B$ act by
\begin{align}
(\alpha_i',\beta_i')&=((1-2h_i)\alpha_i,\ \beta_i+h_i\alpha_i+h_{i+1}\alpha_{i+1}),\label{eq:A}\\
(\alpha_i',\beta_i')&=(\alpha_i+g_{i-1}\beta_{i-1}+g_i\beta_i,\ (1-2g_i)\beta_i),\label{eq:B}
\end{align}
respectively. These formulas are in terms of the old increments and include all wrap-around contributions. They will be used to verify the route formulas.

\begin{lemma}[Exceptional records]\label{lem:exceptions}
An $\A$- or $\B$-record has exactly one good lift unless all of its bags are strict and their cyclic tag sequence consists entirely of stays and advances modulo three. Label the bags $01,02,12$ by $0,1,2$ respectively. On the exceptional tag sequence $d$, every step $d_{i+1}-d_i$ is $S=0$ or $M=1$. If the number of stays is odd there is no good lift (a hole); if it is even there are exactly two (a double). A good word incident to doubles on both sides consists entirely of $X$ tokens.
\end{lemma}
\begin{proof}
Given $x_{i+1}$, the unique orientation rule determines $(x_i,y_i)$ from its $\A$-bag. A tie fixes the propagation, so there is one cyclic lift. With all bags strict, a step between the two-element carrier sets can merge the two possible inputs. Fixing the first bag to $01$ by translating colors, the two carriers merge exactly when the next tag decreases by one; in all other cases they are permuted. A stay reverses the orientation sign and an advance preserves it. A merger makes the cyclic return constant; otherwise the return flips or preserves the two orientations according to the parity of stays. Forward propagation on the $\B$-bags is the same calculation with roles reversed. In an $\A$-double, a positive-sign advance is $X$, a positive-sign stay is $U$, and a negative-sign step is $V$; stays alone change sign. The $\B$ counterpart uses $P,Q,X$, with each $P$ preceded by $Q$. An $\A$-double has each $U$ followed by $V$. Both records strict implies every good token has both increments nonzero, hence is $X$.
\end{proof}
In the proper interior a strict exceptional tag contains each color of tag, and its moves number a positive multiple of three. Indeed each tag count is the omitted-letter count $m-a$, $m-b$ or $m-c$. If the sequence has positive even stays, write their number as $2t>0$ and let $M=m-2t$ denote the number of moves. The gaps $h_0,\ldots,h_{2t-1}$ are the numbers of moves between successive stays, so $\sum h_i=M$; they may be zero. Every nonempty gap appears as a positive $X$-run at exactly one of the two $\A$-double lifts. A chosen gap can be used as a temporary cyclic origin, but all paths and records retain their physical labels.

\section{Weighted routes and reduction to Hall's theorem}
Give every good word weight one. Its incident ordinary records have weight one, holes zero, doubles two. We will reweight words so both records of every side have total one, while keeping all positive-weight witnesses mutually free of mixed matching conflicts. This reduces the problem to Hall rather than to an integral packing of an enormous collection of local repairs.

A \emph{double route} alternates good deletions and one-fault insertions, beginning and ending with deletions. The first deletion is incident to an $\A$-double and the last to a $\B$-double. At each step, the insertion shares the preceding deletion's $\B$-record and the following deletion's $\A$-record. All intermediate deletions are ordinary on both sides. Giving a route weight $w\ge0$ subtracts $w$ from every deletion and adds $w$ to every insertion (multiplicities counted). Hence only the source $\A$-record and terminal $\B$-record lose weight $w$. The reverse sign convention for a hole route, which begins and ends with insertions, adds one unit at its two holes. Appendix~\ref{app:routes} specifies all the physical route formulas and their labelled endpoint shifts.

First remove each all-$X$ word. This accounts for every all-advance double on both sides. For odd stays choose one cyclic MS mark per hole (there is a move and a stay, so a mark exists). The hole routes in Appendix~\ref{app:holes} add one unit per $\A$-hole, with terminal $\B$-tag the starting tag shifted left by two cells. The shift is a bijection on labelled tags. Their deleted words are disjoint: the unique cyclic marker $PU$ or $QV$ recovers the preceding insertion, then the ordinary record determines the preceding good word uniquely; iteration recovers the source and stage. These ordinary words also avoid the markers of every subsequent route type. Thus the remaining problem consists precisely of positive-stay doubles. For a fixed $M$, use units of $1/M$ in physical weight. Each such double must lose $M$ units in total.

\begin{lemma}[Weighted certificate]\label{lem:hall}
Suppose nonnegative weights on physical words give every $\A$-record and every $\B$-record total weight one, and any native conflict between two supported words implies that they share a record. Then a detecting code of size $R_\nu$ exists.
\end{lemma}
\begin{proof}
Join the two records of every positive-weight word in a bipartite graph. A set of $k$ left records sends exactly $k$ units to neighbors of individual capacity one. Hall's condition holds, so a perfect matching exists. Choose a supporting physical word on each matched edge. The chosen words share no record; the hypothesis excludes every other native conflict. No fractional quantity is interpreted as code size.
\end{proof}

\section{A simultaneous path for each nonempty gap}\label{sec:arrows}
For regular expressions write juxtaposition for concatenation, $\eps$ for the empty string, $*$ for zero or more repetitions and $+$ for one or more. Set
\[
 L=(Q\mid PX^*Q)^*,\qquad R=(V\mid VX^*U)^*,\qquad T=(X\mid Q^+P)^* .
\]
The new one-fault families are
\begin{equation}\label{eq:arrows}
 F=f(\eps\mid LQ)(\eps\mid VR),\quad R_1=rLQVRVX^*,\quad S_1=sX^*QLQVR.
\end{equation}
Each expression is read at the indicated fault, then rotated back to the original labelled word. For a factor $L$, let $\bar L$ be the word obtained by replacing $Q$ by $X$ and $PX^jQ$ by $Q^{j+1}P$; these give every $T$ uniquely. Reverse $\B$-pairs from the fault through the prefix before the first $V$ (all pairs if no $V$ occurs). Formula~\eqref{eq:B} gives the following exact, not merely possible, good lifts.
\begin{center}\begin{tabular}{c|l}\toprule
One-fault insertion & Good $\B$-lift at the same cut\\\midrule
$fLQVR$ & $X\bar L XUR$\\
$fVR$ & $XUR$\\
$fLQ$ & $P\bar L X$\\
$rLQVRVX^j$ & $P\bar L XURVX^j$\\
$sX^jQLQVR$ & $Q^{j+1}P\bar L XUR$\\\bottomrule
\end{tabular}\end{center}
The single token $f$ cannot close. The table follows by tracking the previous swapped $\beta$: with incoming carry two, $Q$ becomes $X$, while $PX^jQ$ becomes $Q^{j+1}P$ and again sends two. The first untouched $V$ becomes $U$. In the all-pairs case the last $Q$ contributes two at the initial fault, giving $P$. The inverse swaps reconstruct each insertion for each allowed starting color. Reverse the physical cycle and negate the trits: this interchanges $\A$ and $\B$, $U$ and $P$, $V$ and $Q$, and $r$ and $s$; the union in~\eqref{eq:arrows} is invariant up to the fault cut. This gives the good $\A$-lift of every insertion also.

Direct an arrow from the good $\B$-lift of each insertion to its good $\A$-lift. At their designated cuts the outgoing good strings are precisely
\begin{equation}\label{eq:out}
 TXUR,\qquad PTXURVX^*,\qquad PTX.
\end{equation}
The ordinary outgoing rows have a unique cut and parse. Here is the relevant structural reason. Ignore $X$ and group $P,Q$ together and $U,V$ together. If both groups occur, the unique cyclic transition from the second to the first group determines the cut immediately after the final $U,V$ letter (next non-$X$ is $Q$) or at $P$ (next non-$X$ is $P$). In a row using only $P,Q,X$, the unique $P$ preceded by $X$ determines the third form. If only $U,V,X$ occur, the first form is $X^+UR$. If $R$ ends in $U$ or is empty there is a unique $U$ preceding $X$; if $R$ ends in $V$, the row is a double lift, occurring once for each positive $X$ run. The latter cuts correspond bijectively to the nonempty gaps of an $\A$-double across both lifts. Ties on both sides, or $XP$ on the $\B$-strict side or $UX$ on the $\A$-strict side, exclude a double in the other forms.

The ordinary part of~\eqref{eq:out} is closed under the reflection above, up to rotation. One-group ordinary forms exchange. In the two-group first form write the nonempty groups as
\[
 X^k(Q^+PX^*)^a XU(V^+X^*U)^b V^e,
 \qquad a\ge1,\quad b,e,k\ge0,
\]
where repeated blocks have independent exponents. When $e>0$ its reflection is another first form; when $e=0$ it is the second form, after grouping runs between successive $P$'s and $U$'s. The inverse reflection gives the converse. The distinct cuts, parse choices, ordinary/double partition and reflected language inclusion are also checked by the finite products in Appendix~\ref{app:certs}. Thus ordinary vertices of the arrow support have indegree and outdegree one; double vertices are endpoints of the appropriate orientation.

Furthermore $\#P+\#U$ has the same value at both good ends of each arrow. From the table this value is $1+\#P(L)+\#U(R)$ in the first three cases and $2+\#P(L)+\#U(R)$ in the last two; reflection preserves it. At a double it is $t$. Therefore the unit denomination $1/M=1/(m-2t)$ agrees at all rows of any intersecting arrow paths.

In each fixed length and composition there are finitely many physical rows. Following an outgoing arrow from an $\A$-double must end at a $\B$-double: it cannot enter a directed cycle of ordinary rows without contradicting indegree one. Different endpoint cuts have disjoint ordinary interiors, and the reverse argument accounts for all incoming cuts. We have constructed a simultaneous route for every nonempty gap on both sides.

\section{Completing the service by marked boxes}\label{sec:box}
The high-gap route from Appendix~\ref{app:high} starts at any gap $h_i\ge3$ and transfers three moves to its opposite gap $h_{i+t}$. Its terminal gap color is the original color, and its labelled position changes by a fixed offset. These routes follow the arrows of Section~\ref{sec:arrows}: their insertions lie in $F$, their starts are the designated high-gap cuts, and the terminal reflected cut is a high gap of length $h_{i+t}+3$. Consequently the high routes correspond bijectively to all high incoming cuts and share no ordinary interior with any remaining gap route. Use one unit of service on each remaining route. At every double that leaves
\[
 d=\#\{i:h_i=1\text{ or }2\}
\]
units already supplied; the required extra service is $M-d$. In particular isolated moves need no special uncovered exception.

Distinguish one of the $2t$ stays of each tag as an auxiliary mark. Write $h_j=3c_j+r_j$, $0\le r_j\le2$, and $K_i=c_i+c_{i+t}$ for $0\le i<t$. At fixed ordered residues, opposite totals and color, the marked doubles form an integer box
\[
 (c_0,\ldots,c_{t-1})\in\prod_{i<t}\{0,1,\ldots,K_i\},
\]
with $m$ labelled origins for each vector. A unit edge along an axis is precisely a high transfer in one direction. For a residue-two side at its empty coordinate boundary there is an SMMS route (Appendix~\ref{app:smms}), which sends the vector to itself on the opposite side and shifts its tag by two cells. The other loop needed below is a detour (Appendix~\ref{app:detour}) at a gap of length at least four. A loop here denotes a pair of vertices in the bipartite box with identical vector, not a physical self-loop. Every vector edge or loop gives a bijective translation on the labelled origins; all vectors remain in the same composition by the actual physical swap formulas.

The residual demand separates pointwise:
\begin{equation}\label{eq:demand}
 M-d=C+\sum_{j:r_j>0}\mathbf1_{c_j>0},\qquad
 C=3\sum_{i<t}K_i+\#\{j:r_j=2\}.
\end{equation}
To see this, examine a single gap. For $r=0$ it contributes $3c$; for $r=1$ it contributes $3c+\mathbf1_{c>0}$; for $r=2$ it contributes $3c+1+\mathbf1_{c>0}$.

\paragraph{Constant part.} Use $C$ copies of a perfect vector matching. If any $K_i$ is odd, pair successive integers on that axis in both directions. Otherwise, if a residue two occurs, leave its boundary point fixed by its SMMS loop and pair the remaining consecutive integers on that axis. In the remaining case all $K_i$ are even and residues are at most one. Pair positive entries along the first nonzero axis, leaving the all-zero first-half corner. There the opposite gaps are multiples of six plus zero or one; if $C>0$ at least one gap is at least six. Use the large detour on that gap. If no such gap exists then $C=0$ and no constant service is needed.

\paragraph{Indicator part.} For each opposite pair use the following independent assignments, with $x=c_i$ and $K=K_i$.
\begin{itemize}[leftmargin=*]
\item For even $K$, the first nonzero residue requests the interval $1,\ldots,K$, and the second nonzero residue requests $0,\ldots,K-1$. Each is paired consecutively in both directions; both may be added.
\item For odd $K$ with both residues nonzero, use every consecutive edge in both directions. This supplies one unit at either end and two in the interior.
\item For odd $K$ with exactly one nonzero residue, pair the interior $1,\ldots,K-1$. On the missing face where the nonzero-residue coordinate is $K$, apply the constant matching procedure to the remaining axes. If there is no odd axis and no other residue-two loop, only a corner remains. The distinguished gap is $3K+r$, $r=1$ or $2$, at least four and congruent to four or five modulo six; its opposite is zero. All other gaps are zero or one modulo six. Use the small detour there.
\item Two zero residues request no indicator service.
\end{itemize}
These assignments give the requested row and column sums at each marked vector, not merely in aggregate. The bijective origin translations give the same equalities at every labelled marked vertex. Forget the mark by averaging over its exactly $2t$ possible stays. This remains correct when the tag is periodic: the marked physical positions are distinct even if their tag strings have rotational symmetry. No quotient by rotations has been made. A marked source requests at most one small-detour unit, since that situation requires exactly one odd axis. Hence after averaging its small-detour weight is at most one unit as well. Together with the initial gap routes,~\eqref{eq:demand} supplies $M$ units at every double on both sides.

\section{Native safety and physical capacity}\label{sec:capacity}
A proof of record saturation alone is not enough: two words having different $\A$ and $\B$ records may conflict through a mixed matching. We now check the supported physical words, and also the total weight charged at an individual deletion.

Call an effective matching one with its equal-letter swaps removed. If it has both an $\A$ and a $\B$ swap, there is an end of an $\A$ run and a beginning of a $\B$ run. At the end of the former the strict $\A$-pair is reversed while its following first letter is fixed. At the beginning of the latter the strict $\B$-pair is reversed while its preceding first letter is fixed. The two sites are distinct by disjointness. At each, the local orientation test toggles. Thus among two words in a mixed conflict there must be faults at two distinct cells in total. In particular no full-good word and at-most-one-fault word can have a mixed conflict. It remains to compare the one-fault insertion languages. Appendix~\ref{app:certs} gives the 19 regular overlanguages, their exact cyclic native products and the finite emptiness certificate for all 190 unordered pairs. All colors and offsets are included. Any surviving conflict is therefore pure $\A$ or pure $\B$, and implies a shared record.

We must also avoid excessive deletion weight. The support checks in Appendix~\ref{app:certs} give the following bounds on physical rows.
\begin{enumerate}[leftmargin=*]
\item At a double leaf, all assignments together use at most its $M$ units; hence no individual physical leaf loses more than one. The all-$X$ and hole operations are separate. A positive-stay double word cannot be a double on both sides by Lemma~\ref{lem:exceptions}.
\item A high-route ordinary deletion belongs to exactly one marked transfer and is disjoint from the initial gap service. A large detour ordinary deletion is unique and disjoint from the other route types. Either is charged at most one physical unit, because service at its source is at most $M$ units.
\item An ordinary SMMS deletion is unique to its marked route. It may also occur on at most one initial gap path. Its source has a gap two, so its SMMS weight is at most $M-1$ units. The integer $\#P+\#U=t$ at every internal SMMS row, therefore its unit denomination at an overlap is the same as the gap path's. The combined cost is at most $M$ units.
\item Each ordinary small-detour word occurs on at most two such routes, counting multiplicity. For each of its sources at most one small unit is assigned after averaging, and $M\ge6$ because a gap is at least four and $M$ is a multiple of three. The total small cost is at most $1/3$ in physical weight even if the denominators differ. Small rows are disjoint from other ordinary route classes by the cyclic language products.
\item Every other ordinary gap deletion costs at most its one unit.
\end{enumerate}
No physical word receives negative weight. Every record has weight exactly one after all additions and deletions. The weighted certificate, Lemma~\ref{lem:hall}, proves attainment of~\eqref{eq:upper} in the proper positive interior. Notice that this is a single simultaneous unrooted selection, not a union of previously optimized finite or parametric codebooks.

\section{Boundary compositions, binary deficit and total}\label{sec:boundary}
If a ternary composition is not proper positive interior, a strict exceptional record with a move is impossible: advances visit all three tags, and every letter is omitted by some bag, forcing each count to be strictly below $m$. A strict exceptional record with no moves is a constant bag, hence exactly balanced binary. Consequently for every boundary composition other than balanced binary, each record has one good lift and the set of good words is detecting by the mixed-fault argument and unique records. This attains $R_\nu$.

In the balanced binary case $(m,m,0)$ up to color permutation, there is one all-mixed exceptional record per side. For odd $m$ both are holes; good words give $R_\nu-1$. For even $m$ both have two lifts; they share no word since an all-$X$ word uses all three colors. Delete one leaf at each exceptional record, giving $R_\nu-1$. The upper deficit is necessary. For even $m$ the two opposite alternating all-tied $\A$-records $00,11,00,11,\ldots$ have unique lifts, and the same all-mixed $\B$-record, so both cannot be used. For odd $m\ge3$, if a representative of the all-mixed $\A$-record were chosen, some adjacent first letters coincide on the odd cyclic list. Swap the intervening $\B$-edge to produce adjacent opposite ties. All remaining aligned pairs may simultaneously be independently oriented, so every word in this different $\A$-record is forbidden. Saturation is impossible again. These arguments exhaust all compositions, completing Theorem~\ref{thm:main}.

\section{All-alphabet asymptotic result and scope}
The prior general-alphabet finite sandwich gives an independent context for the finite ternary theorem. Let $Q_q=q(q+1)/2$ and $P_q=q(q-1)/2$. For $m\ge2$,
\begin{equation}\label{eq:sandwich}
 Q_q^m-2P_q^m\le D_q(2m)\le Q_q^m.
\end{equation}
For clarity, the upper bound is the same record counting. The lower bound uses the local orientation test for an arbitrary linearly ordered alphabet: allow an adjacent equality or one of the three cyclic orders of a strictly increasing triple. Reversing any unequal adjacent pair toggles this predicate. Every $\A$-record with a tied bag has a unique good lift by backwards propagation; there are $Q_q^m-P_q^m$ such records. Choose their good lifts. By the toggle property, a changed good-to-good matching must be a full perfect matching. There is no $\A$ conflict. A full effective $\B$ swap entails all its bags strict, and each strict $\B$-record has at most two good lifts by forward propagation from a first letter. Remove at most one per strict $\B$-record. At most $P_q^m$ are removed. This proves~\eqref{eq:sandwich}. The exact native finite sandwich was separately verified in Lean 4.19 under the declaration \texttt{AllQ.native\_finite\_sandwich}; the corresponding archived proof uses only the standard axioms of Lean listed in the replay. The real-valued logarithmic limit is an elementary consequence, not a separate Lean calculus formalization:
\[
 \lim_{m\to\infty}\frac{\log_q D_q(2m)}{2m}=\frac12\log_q\!\left(\frac{q(q+1)}2\right).
\]
For binary $D_2(2m)=3^m-1$, already contained in the boundary theorem above and separately kernel-verified by \texttt{Cycle.indexed\_binary} and its fixed-weight form \texttt{Cycle.indexed\_weight} for $m\ge2$. The archived signatures and standard axiom lists are supplied as independent earlier evidence. For ternary the exact finite result is stronger than the rate statement. The finite optimum for general $q\ge4$ at arbitrary lengths is not claimed here. The earlier finite short-cycle and special-composition certificates are useful controls, not dependencies of the new unrestricted ternary construction.

\section{Exact finite detection on a path, every alphabet}\label{sec:path}
The same orientation test has a particularly simple consequence when the seam is absent. This is a separate theorem, not an extension of the finite cyclic result to larger alphabets.
\begin{theorem}[Finite path optimum]\label{thm:path}
For a labelled path with $n=2m+e\ge1$ positions, $e\in\{0,1\}$, a fixed alphabet of size $q\ge2$ and composition $\nu$, the detecting optimum is
\[
 [\boldsymbol z^\nu]\left(\sum_{i\le j}z_i z_j\right)^m
                   \left(\sum_i z_i\right)^e.
\]
Consequently $D_q^{\rm path}(n)=Q_q^m q^e$.
\end{theorem}
\begin{proof}
Write the path $x_0 y_0\cdots x_{m-1}y_{m-1}$ followed by $x_m$ when $e=1$. When $e=0$, use a fixed virtual $x_m=0$ only for the local test; it is not a channel position. Record the unordered aligned bags plus the real singleton $x_m$ when present. Sharing a record gives a pure aligned conflict, hence the coefficient upper bound. For each record, proceed right to left starting with the fixed real or virtual endpoint. At every pair choose its unique orientation for which $(x_i,y_i,x_{i+1})$ has adjacent equality or even order relative to its increasing triple of distinct symbols. This obtains one representative of every record, preserving content.

Suppose a nontrivial effective matching connects two good representatives. If an aligned A swap is effective, choose the rightmost such swap at $i$. Its following $x_{i+1}$ is unchanged: B at $i$ shares an endpoint with the A swap and A at $i+1$ is absent by choice, with the final virtual or real endpoint also covered. Reversing the unequal A pair while fixing that third letter toggles goodness, a contradiction. When no A swap is effective, choose the leftmost effective B swap $(y_i,x_{i+1})$. Then $x_i$ is fixed, because preceding B at $i-1$ is absent and no A is effective. Again local goodness toggles. Hence no two good representatives can conflict. The construction is linear time in path length given its record, and summing coefficients yields the unrestricted total.
\end{proof}
For the all-distinct composition the corresponding path permutation result is already known (K\"orner, Simonyi and Sinaimeri \cite{KSS}, Theorem 1, after using inverse permutations to compare the positions of each symbol). Displacement at most one on a linear path is precisely a matching of adjacent transpositions. See also Bereg et al. \cite{Bereg}, Theorem 7, and Ben Shimon and Zabokritskiy \cite{BSZ2}, Proposition 34. No novelty is asserted for that case. For repeated symbols we use the known unordered-adjacent-pair upper-bound argument \cite[Section 7.1]{BSZ1} and \cite[Section 6.1]{BSZ2}, restricted to the prescribed composition. The proof above establishes finite attainment for all compositions, including repeated symbols, subject to independent review of priority. The separate eight-module Lean proof verifies both optima against the literal path matching model; independent mathematical audits and finite controls are supplementary. The virtual endpoint is used solely to assign orientations and never participates in a swap. In particular this proof cannot be copied to the cycle, where there is no fixed final carrier.

\section{Verification status, relation to literature, and disclosure}
The alternating-pair upper bound also appears for path detection in the radius-one limited permutation channel \cite[Section 7.1]{BSZ1}. It extends to cycles by restricting to either alternating matching, but does not by itself supply cyclic attainment or exclude mixed seam errors. The work on displacement-limited permutation codes \cite{LSY}, graph matching routing \cite{ACG}, and disjoint adjacent transposition correction \cite{KKG} concerns related but distinct settings; the latter correction problem asks for disjoint output sets. The subsequent path work \cite{BSZ2} gives a finite lower bound using stable occurrence labelling and averaging within each type class (Theorem 35), thereby obtaining first-order large-alphabet behaviour, and improves small-alphabet lower bounds using weak zigzags (Theorem 36). Section 8, question 4 asks for the exact fixed-alphabet detecting capacity. The finite path theorem above gives exact attainment and thus the corresponding fixed-alphabet rate in the labelled path model, whereas the cyclic theorem addresses a different relation with the seam. In a theorem-specific literature review updated on 29 December 2026, we found no theorem establishing these repeated-symbol path or finite ternary cyclic equalities in the checked primary sources. This is provisional evidence, not a priority certification; neither exhaustive coverage nor external peer review is claimed.

The complete ternary proof uses explicit finite-state computations. The primary evidence and independent reimplementations have been archived and replayed; the appendices define what is checked, why the checks cover unbounded lengths and how they connect to the proof. The code is intended for reproducibility, not a claim of an efficient practical encoder. The finite literal checks include matching extraction and every native matching mask through $C_{16}$; these do not substitute for the universal route, weight and automata arguments. The exact finite ternary cyclic and all-alphabet linear-path optima are formalized in stock Lean~4.19.0. Their fixed-composition and unrestricted declarations include
\begin{lstlisting}
A2.DetourRegex.exact_ternary_cyclic_detection
A2.DetourRegex.exact_unrestricted_ternary_cyclic_detection
A2.LinearPath.exact_all_alphabet_path_pointwise_detection
A2.LinearPath.exact_all_alphabet_path_pointwise_unrestricted
\end{lstlisting}
 All these headline axiom reports contain only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; none depends on admitted proofs, custom axioms or native-compiler reflection. The entire 1,105-module source-only cyclic packet was freshly compiled in dependency order on 29 December 2026 under stock Lean~4.19.0 (commit \texttt{6caaee842e94}), in a clean build tree. Every compiled object digest and normalized log matched its pinned reference; the completed replay receipt includes the source manifest, fresh logs, journal, and terminal axiom reports. Independent readers can reproduce the build as described in Appendix~\ref{app:lean}. The standalone eight-module path proof has passed fresh and independent cold source replays. The real-logarithmic limit is an elementary mathematical corollary of the separately formalized finite cyclic sandwich, not a separate Lean real-analysis declaration. Formal verification does not establish novelty, practical performance or independent human peer review. The human contributor directed and curated the research program, selected and prioritized research targets, and commissioned independent checks and formal verification. AI systems, principally OpenAI ChatGPT and Codex (including Astra-series models), produced substantial mathematical derivations and proof development, computational certificates, independent machine-assisted audits, Lean formalization including final assembly, and manuscript drafting; Google Gemini assisted public-literature research. No AI system is listed as a contributor. The checks reported here are mathematical and machine-assisted checks, not independent human peer review. The named human contributor is responsible for the submission and its disclosures.

\appendix
\section{Explicit route constructions}\label{app:routes}
All formulas in this appendix refer to physical cyclic token words and use~\eqref{eq:A}--\eqref{eq:B}. Subscripts are read modulo the stated cycle length. The temporary root is always recorded and undone when physical words are compared. Uppercase row letters in these displays are tokens, not alphabet letters of the transmitted word. Products have independent nonnegative exponents subject to the given gap data. The local mask equations verify every adjacent deletion/insertion record equality, so every listed row is a physical word of the original composition.
\subsection{Hole transport}\label{app:holes}

Superscript \(+\) in regular expressions means a positive repetition.

Rotate the chosen MS to positions 0 and 1, set \(x_0=-d_0\bmod3\), and
start with the insertion \(rV L\). On the remaining steps generate \(L\)
by the A sign rule starting positive, ending positive. Thus \[
  L\in(X^* U V^+)^* X^* .
\] The two initial sites have the desired A bags. Indeed at the first
move r replaces the usual X, so the next sign is negative, and the stay
V returns it to positive. All subsequent tags then follow by the sign
rule.

With processed prefix \(p\) initially empty and remaining suffix \(L\),
perform \[
 p\,rV L\quad\longrightarrow\quad p\,PU L
       \quad\longrightarrow\quad p\,Qs L .
\] These are insertion, deletion, insertion. Use a single B swap at
\(j=|p|\) and then one A swap at \(j+1\). If \(L=X^\ell\), finish.
Otherwise write \(L=X^u U V^{v+1}L'\) using the maximal V run and
proceed \[
 p\,Qs L \quad\longrightarrow\quad p\,Q^{u+2}V^{v+2}L'
 \quad\longrightarrow\quad p\,Q^{u+1}P X^v r V L'.
\] Here delete then insert. The B swaps run from \(j+1\) through
\(j+u+1\), the A swaps from \(j+u+2\) through \(j+u+v+2\). These
formulas follow by the two increment identities. The last insertion is
the start of the next stage with enlarged prefix. All these operations
preserve \(x_0\).

The terminal B record is the starting A tag string shifted left by
\textbf{two pair indices}, irrespective of the mark. To verify, align the
initial A stream starting at cell 2 with the terminal B stream starting
at 0. Write primes for the terminal letters. Initially
\(x'_1=x_2=x_0-1\). For each paired block \[
   X^u U V^{v+1}\quad\text{against}\quad Q^{u+1}P X^v
\] the B pair is the reversed A pair. Indeed \(\beta'_i=-\alpha_{i+2}\)
and \(x'_{i+1}=x_{i+2}\), the latter propagating because the next
terminal token has total increment equal to the current initial token's
total, including the Q starting the next block. Finally align
\(X^\ell r V\) with \(Q s X^\ell\). The first Q again gives the reversed
pair. If the starting color at this initial tail is \(z\), the s gives
the ordered pair \((z-1,z)\), and succeeding X pairs start at
\(z+1,z,z-1,\ldots\). This gives the original order at the interior
pairs and reversed order at the last V. For \(\ell=0\) the s itself
gives the reversed V. This proves the claimed shift. It is a bijection
on the hole tags without any rotation quotient.

A deletion in this operation has a unique cyclic PU or QV. In the first
case undo the singleton B at P. In the second undo B on all but the
first Q of the maximal Q run just before the indicated V. The prefix
\(p\) is empty or ends in P or X, and \(L'\) is empty or starts in U or
X. These facts make the markers unambiguous also at the seam. Every
deletion has ties on both sides. The recovered preceding insertion
either has the initial A hole or has an ordinary A record whose unique
good lift is the preceding deletion. Repeating reconstructs the start,
proving disjointness of all deletion lists and absence of repetitions in
any one list. The argument terminates on any generated occurrence by its
finite stage index. The starting hole has only one chosen mark.

\subsection{SMMS route}\label{app:smms}

Here is the second operation. Take any cyclic SMMS and make the first M
site 0. Use the positive initial A sign and \(x_0=-d_0\). The full-good
lift begins \[
 W_{10}=XX\,\prod_{j=1}^t U V^{a_j+1}X^{b_j},
 \qquad t\ge1,\quad a_j,b_j\ge0,\quad b_t=0 .
\] In fact the two M steps are positive, the next S flips to negative,
the following negative advances and next S give the V run, and the final
marked S is at \(m-1\). All stays are paired in this description.

For \(1\le i\le t\), abbreviate \[
\begin{aligned}
 p_i&=\prod_{j<i} Q^{a_j+1}P X^{b_j},&
 r_i&=\prod_{j<i} X^{a_j} Q^{b_j+1}P,&
 p'_i&=\prod_{j<i} P X^{a_j} Q^{b_j+1},\\
 C_i&=\prod_{j=i}^t U V^{a_j+1}X^{b_j},&
 T_i&=\prod_{j=i}^{t-1} U V^{b_j+1}X^{a_{j+1}} .
\end{aligned}
\] Put \(C_{t+1}=\epsilon\). Let \(G_i=V\) for \(i=t\), and otherwise
replace the first U of \(T_i\) by V and append one U. With
\(a=a_i,b=b_i\) the entire operation at stage \(i\) is \[
\begin{array}{c|l}
 \text{delete }W_{i0}& X p_i X C_i\\
 \text{insert }D_{i0}& f p'_i Q V^{a+2} X^b C_{i+1}\\
 \text{delete }W_{i1}& X P r_i X^{a+1} T_i X\\
 \text{insert }D_{i1}& f X r_i X^{a+1} T_i X\\
 \text{delete }W_{i2}& X X r_i X^{a+1} T_i U\\
 \text{insert }D_{i2}& f p_i Q^{a+2} G_i\\
 \text{delete }W_{i+1,0}& X p_i Q^{a+1}P X^{b+1} C_{i+1}.
\end{array}
\] Count the last deletion as the start of the next stage, just once.
The starting trit stays fixed from W to D and decreases by one from D to
W, thus returning every three steps.

\subsubsection{Record equalities}\label{record-equalities}

Every W to D uses B swaps on the prefix of length \(j\). In order the
three values of \(j\) are \[
  |p_i|+2,\qquad 1,\qquad |p_i|+a+3 .
\] Every D to the next W uses A swaps at 0 and on \([j,m)\), except in
the middle step which uses only 0. This can be checked symbolically with
the increment identities above. Here are details for variable exponents.

\begin{itemize}
\tightlist
\item
  A B sweep starts by changing the first X to f, sending increment 1 to
  the right. With incoming 1, each \(Q^{a+1}P X^b\) becomes
  \(P X^a Q^{b+1}\) and sends 1. The next X becomes Q and the first
  unswapped U receives 1 to become V. Thus we get the first D. To return
  by A, the root changes f to X and sends 2 to the left around the seam.
  In right-to-left order a V run with incoming 2 turns to X, then U
  turns to V and sends 1. Each intervening X run with incoming 1 turns
  to V, then the next V becomes U sending 2. In particular a V run of
  length \(a+2\) followed cyclically by the root becomes \(X^{a+2}\)
  when \(i=t\). When followed by further blocks, its last V turns to U
  and the others to \(X^{a+1}\). The preceding unswapped Q receives 2 to
  become P. Use \(p'_i P=P r_i\).
\item
  A single B changes XP to fX. A single A at 0 changes the f to X and
  the last X to U.
\item
  For the third B sweep the second X becomes Q, then each
  \(X^a Q^{b+1}P\) becomes \(Q^a P X^b Q\) sending 1, then \(X^{a_i+1}\)
  becomes \(Q^{a_i+1}\). The first unswapped U becomes V. The A return
  with incoming 2 on \(G_i\) gives \(X^{b_i+1}C_{i+1}\). In detail the
  final U turns to V sending 1, each \(X^{a_j}\) turns to \(V^{a_j}\),
  and the preceding last V turns to U sending 2. The remaining V run
  turns to X. The prefix of \(G_i\) has \(b_i+2\) V's so leaves
  \(b_i+1\) X's. For the terminal singleton V the return is X. The last
  unswapped Q again turns to P.
\end{itemize}

Consequently all physical words exist in the exact composition. The last
deletion is \(X p_{t+1}X\), with \(p_{t+1}\) defined by the same
product. Its ordered B stream equals the original ordered A stream
shifted left by two cells. In increments,
\(\beta'_i=\alpha_{i+2},\ \alpha'_{i+1}=\beta_{i+2}\), by the displayed
blocks, and \(y'_0=x_0+1=x_2\). In particular the terminal B double is
independent of the chosen mark on the tag string. This is a bijection
onto all B doubles of the same sweep class.

\subsubsection{No shared full-good
costs}\label{no-shared-full-good-costs}

The first W is incident to an A double, the last W to a B double, and
neither is incident to both. Internal W rows are ordinary on both sides.
For \(W_{i0}\), \(1<i\le t\), there are ties of both types. The
\(W_{i1}\) have P, and the initial XP excludes a B double. The
\(W_{i2}\) have U, and the cyclic UX excludes an A double.

There is a unique cyclic marker in each internal W. It is VXQ in
\(W_{i0}\), XP in \(W_{i1}\), UX in \(W_{i2}\), with root the X of VXQ,
the X of XP or the X of UX respectively. Directly from the products,
only one of these markers occurs in each row. For example any X run
following V in the interior is followed by U or continues to another X
at the seam in \(W_{i1}\), and the other P's are preceded by Q. None of
these rows, including endpoints, has PU or QV. Hence they also avoid all
hole deletions.

Given an internal W and this root, the preceding D is forced. Its A
record agrees, its strict root pair must be flipped, and every other
site is good so backward propagation is unique. Its B record then
recovers the preceding W uniquely because that preceding W is ordinary
on B. Continue to the initial A double. This proves disjointness of all
internal deletions, including absence of loops within a list. Endpoints
are disjoint by the two bijections and the single choice per source. No
internal deletion competes with an unrelated double leaf or an all-X
removal. In the weighted assembly, multiple routes may share a double
leaf; its total assigned cost is controlled at that double.

\subsection{Opposite-gap high transfer}\label{app:high}

Fix a gap with \(h_0\ge3\), rotating coordinates so its first M is at 0.
Put \(u_0=h_0-3\) and \(u_j=h_j\) elsewhere, with subscripts cyclic
modulo \(2t\). Start at the positive A lift and \(x_0=-d_0\) for the
initial tag \(d_0\). There are \(t\) insertions and \(t+1\) deletions.
The initial and final deletions are incident to A and B doubles
respectively. A step always goes from a deletion to an insertion with
the same B record, then to the next deletion with the same A record.

For \(0\le i<t\) define \[
\begin{aligned}
 P_i&=\prod_{j=0}^{i-1}Q^{u_{1-i+2j}+1} P X^{u_{2-i+2j}},\\
 C_i&=\prod_{j=0}^{t-i-1} U V^{u_{i+1+2j}+1} X^{u_{i+2+2j}},
 \qquad\text{omitting the last factor }X^{u_{-i}},\\
 W_i&=X^{u_{-i}+2} P_i X C_i .
\end{aligned}
\] Here \(P_i\) is a product and the single \(P\) inside it is a token.
The omission in \(C_i\) leaves its last V run intact. \(W_0\) is the
starting A double lift by the sign rule of the preceding orientation and
sweep rules.

At \(W_i\), swap B at the first \(j_i=u_{-i}+3+|P_i|\) cells. The
resulting insertion is \[
 D_i=f\ \left(\prod_{j=0}^{i-1} Q^{u_{-i+2j}+1} P X^{u_{1-i+2j}}\right)
        Q^{u_i+2}\ V\, C_i[1:] ,
\] where the slicing removes the first U. Indeed the initial X gives f,
further X's give Q, each \(Q^{a+1}PX^b\) becomes \(PX^aQ^{b+1}\) and the
unswapped U becomes V. The first trit is unchanged. Then swap A at root
0 and on \([j_i,m)\). The return changes f into X, the last Q before V
into P, sends 2 backward into \(V C_i[1:]\), and decreases the root trit
by one. The right-to-left rules from the preceding orientation and sweep
rules turn V's into X while carrying 2, turn U into V sending 1, turn
X's into V while carrying 1, and turn the next V into U sending 2. Thus
for \(i+1<t\) the resulting row is \[
 X P_{i+1} X C_{i+1} X^{u_{-i-1}+1}.
\] Move the coordinate origin backward by \(u_{-i-1}+1\) cells to obtain
\(W_{i+1}\), increasing the original starting trit of this step by
\(u_{-i-1}\) modulo three. If \(i=t-1\) the A return instead gives the
terminal deletion \[
                  W_t=X P_t XX
\] without a coordinate change, with \(P_t\) given by the same product.
The formulas include zero exponents. The literal swaps preserve exact
composition.

\subsubsection{Labelled endpoint}\label{labelled-endpoint}

The B tag at \(W_t\) has gap 0 decreased by three, gap \(t\) increased
by three, and all other gaps unchanged. Its corresponding gap 0 now
starts \textbf{one cell later} than the starting A gap 0, with precisely
the same tag color. To check, read \(X P_t XX\) as a strict B lift. A
change of sign from the current B increment to the next gives a stay on
the departing site. The initial X therefore precedes gap \(1-t\), the
\(Q^{a+1}\) and \(P X^b\) runs each contain \(a,b\) advances
respectively, and the final positive run wraps through the first X,
giving the extra three advances to gap \(t\). The origin has moved by
\(-\sum_{j=1-t}^{-1}(h_j+1)\), while the start of gap 0 is
\(1+\sum_{j=1-t}^{-1}(h_j+1)\) after the terminal origin. Its tag equals
the initial color because the first terminal B tag is
\(d_0-\sum_{j=1-t}^{-1}h_j\) by the trit updates, and those same
advances occur before gap 0. This verifies the seam as well. If a
different stay has been distinguished for bookkeeping, the positions of
all gap starts change by fixed offsets given the chosen move and the two
gap vectors. Each corresponding start retains its tag since the changes
are multiples of three.

\subsubsection{Simultaneous disjointness and mixed
swaps}\label{simultaneous-disjointness-and-mixed-swaps}

For \(1\le i<t\), \(W_i\) has both types of tie, hence both records
ordinary. Its cyclic token string has a unique occurrence
\(V X^{\ge2} Q\), at the start of the displayed formula. All other X
runs after a V end at a U. There is no XP, UX, PU, QV or VXQ. Thus there
is no internal deletion shared with the preceding orientation and sweep
rules, including the case with a gap of precisely two. The last X in the
marked run is the preceding step's root. The preceding D is forced by
the A record, the flip at this root and deterministic backward
propagation. The preceding W is then uniquely determined by the ordinary
B record. Repeating reconstructs both the source and the actual mark.
Hence even different marks on the same initial record cannot share an
internal deletion. For \(t=1\) there is no internal deletion. Endpoints
of chosen routes are disjoint whenever their A starts and B ends are
individually distinct, since a positive-stay double is never a double at
both ends of a full-good word.

The new insertions all lie, up to rotation, in \[
 Z=f(Q^+PX^*)^*Q^{2,}V^{2,}(X^*UV^+)^* .
\] The mixed-swap test in Appendix~\ref{app:certs}
includes this overlanguage and all prior insertion types. In order
against \(D_0,D_1,D_2,H,Z\), the reachable state/arc counts are
1358/3008, 1483/3035, 2282/4636, 3233/7500, 2604/5956. Mixed conflicts
with full-good words are impossible by local uniqueness. As before, only
record incidence remains to be checked.

\subsection{Large and small detours}\label{app:detour}

Rotate the chosen gap to 0. Write the gaps \(g=h_0,h_1,\ldots,h_s\),
where \(s=2t-1\). For a large detour, \(g\ge6\) and every gap is 0 or 1
modulo six. For a small detour, \(g\ge4\) is 4 or 5 modulo six, its
opposite gap is zero, and every remaining gap is 0 or 1 modulo six. The
local formulas apply to either. A deletion-to-deletion step \(T_i\)
means reversing the strict B pair at \(i\) and restoring goodness
forward everywhere else, thereby creating exactly one fault f at \(i\).
Insert that word. Reverse its A pair at \(i\) and restore goodness
backward to get the next full-good deletion. The following explicit
formulas verify existence. The coordinate system stays fixed throughout.

Define the strings \[
\begin{aligned}
 L_j &= \begin{cases}X^{g-1}&j\ \mathrm{odd},\\ X Q^{g-2}&j\ \mathrm{even}\end{cases}
  \ \prod_{a=1}^{j-1}
  \begin{cases}Q^{h_a+1}&a\equiv j\pmod2,\\ P X^{h_a}&a\not\equiv j\pmod2,\end{cases}\\
 S_j &= \prod_{a=j+1}^{s}
  \begin{cases} U V^{h_a+1}&a\equiv j\pmod2,\\ X^{h_a}&a\not\equiv j\pmod2,\end{cases}\\
 E_j &= \epsilon\ \text{for odd }j,\qquad E_j=X\ \text{for even }j .
\end{aligned}
\] Write \(L_{j+1}(k)\) for \(L_{j+1}\) with its final \(X^{h_j}\)
replaced by \(X^k\).

The starting A double lift is \(X^g U V^{h_1+1}S_1\) with \(x_0=-d_0\).
Perform \(T_{g-2}\) three times. With \(a=h_1\), put
\(J=X^a\prod_{b=2}^s (UV^{h_b+1}\ \text{if }b\text{ even, else }X^{h_b})\).
The three consecutive insertion/deletion pairs are \[
\begin{array}{ll}
 X^{g-2} f Q V^{a+2}S_1 & X^{g-3} U X Q V^{a+2}S_1\\
 X^{g-3} U f P U V^{a+1}S_1 & V^{g-2} X Q V J U\\
 V^{g-2} f P U J U & X^{g-1} P X V^{a+1}S_1 .
\end{array}
\] Here B acts on just the two cells \(g-2,g-1\) each time. The A masks
have lengths \(1,m-1,m-2\), ending at \(g-2\) cyclically. In the last
mask the two excluded cells are \(g-1,g\). The second and third A
corrections change \(x_0\) by opposite amounts.

For each \(j=1,\ldots,s\), and successively \(k=0,\ldots,h_j\), start at
\[
    L_j Q^k\, PXV\, V^r S_j E_j,\qquad r=h_j-k .
\] Two steps at the central X of PXV replace the triple by \[
                    PXV\ \to\ PfO\ \to\ OXO\ \to\ OfU\ \to\ QXU .
\] Both use only the single B and single A swap at that X. This is the
short detour. In particular it need not satisfy the long-step hypothesis
in the high transfer.

Next use \(T_0\) once for odd \(j\), twice for even \(j\). If \(r=0\)
and \(j<s\), the result is the start of stage \(j+1,k=0\). In all other
cases it is \[
  L_{j+1}(k)\ QV\
  \begin{cases}
    X^{r-1} U V^{h_{j+1}+1} S_{j+1} E_{j+1},&j<s,\ r>0,\\
    X^r,&j=s.
  \end{cases}
\] Now use \(T_0\) twice for odd \(j\), once for even \(j\). If \(r>0\)
this gives the next \(k\) of the same stage. At \(j=s,r=0\) it gives the
terminal deletion \[
                      L_s Q^{h_s+1} P X.
\]

\subsubsection{Local verification of the
display}\label{local-verification-of-the-display}

All identities can be checked by the increment rules in the earlier
orientation and sweep rules. Here are the details for the
variable-length transitions. During a prefix B reversal, the initial X
becomes f and sends 1. A run of further X's with incoming 1 becomes Q's.
A run \(Q^{a+1}\) with incoming 1 becomes \(P X^a\) and sends 2. A
following \(P X^b\) becomes \(Q^{b+1}\) and sends 1. At the end of the
reversed prefix a carry of 2 changes the first unswapped X to P, or V to
U. These are precisely the two endings in the formulas after the local
detour and in the return from the QV row.

For any transition from an odd prefix \(X^{g-1}\), this B sweep is
followed by the root and suffix A reversal. For a transition from an
even prefix \(XQ^{g-2}\), the B sweep gives an insertion beginning
\(f P X^{g-3}\). A at 0 alone turns that into \(X P X^{g-3}\) and
changes the trailing X to U. The second B step is just at 0, giving
\(f X^{g-2}\) and leaving the rest unchanged. Now do the root and suffix
A reversal. The sole exception to the A singleton is the very last
transition out of a QV row with no trailing X. There the first insertion
ends PU, A reverses the root and last cell, changing PU to QV. The
second insertion ends QV and its A correction yields PX.

For the suffix A reversal, read right to left starting with carry 2 from
the root, using the old A increments. A V with incoming 2 turns to X,
sending 2. U with incoming 2 turns to V sending 1. X with incoming 1
turns to V sending 1. V with incoming 1 turns to U sending 2. These four
conversions process the remaining alternating runs. At the left end, the
U that follows the last P has two possible incoming carries. If \(r>0\)
or \(j=s\), U receives 2, yielding QV. If \(r=0,j<s\), U receives 1, and
its own A correction is unnecessary since the unchanged U with added 1
is already X. The P thus stays P, giving the next PXV. On the return
from QV the U produced by B is likewise left unchanged on A when it
receives 1, becoming X after P. If a trailing X is present in the
even-prefix row, the first A step has already converted it to U, which
supplies the starting carry 1 into the preceding X run. This verifies
the displayed changes including empty runs.

The three-step startup and each local conversion preserve \(x_0\). Every
\(T_0\) decreases it by one. The total number of \(T_0\)'s is divisible
by three, since each nonterminal stage change uses 1 then 2 in
consecutive odd/even pairs, and the other transitions use three each.
Thus the terminal ordered B stream is the original ordered A stream
shifted left by two cells, by the same increment comparison as in the
earlier orientation and sweep rules. Every swap preserves composition.
The number of insertions per route is \[
    3+5\sum_{j=1}^s h_j +3s+2+(s-1)/2.
\]

\subsubsection{Ordinary rows and route
markers}\label{ordinary-rows-and-route-markers}

All internal deletions are ordinary on both sides. Each contains at
least one A tie and one B tie, except possibly rows containing XP with
no B tie, or UX with no A tie. The XP and UX exclusions of the earlier
orientation and sweep rules show that these exceptions are ordinary as
well. The starting and terminal rows are double on only one side.

The supplied finite-state verification uses regular supersets obtained
by erasing the correlations among exponents of the displayed formulas.
The exact strings are in products.py, using the same regex parser as the
earlier orientation and sweep rules. They are small enough to inspect
directly. The first three entries of U are the startup insertions, the
next two are the two parity types of the local conversion. The remaining
six are the odd forward, odd return in two steps, even forward in two
steps and even return, in that order. The suffix products denoted A and
T in that file are \((X^* U V^+)^*\) and that expression followed by
\(X^*\). For large detours the original list uses \(g\ge6\); lowering
its fixed initial powers by two covers the small detours. The exact
product list is given in Appendix~\ref{app:certs}.

For large-detour deletion disjointness replace the X at the preceding
insertion's fault index by o. This mark is always on an X in the
following internal deletion. The fourteen expressions returned by
pieces() are obtained as follows. In order they are the three startup
deletions, later odd starts with \(j=1,k>0\) or \(j>1\), even starts,
the OXO and QXU rows in each parity, the odd QV row and odd return
intermediate, and the even forward intermediate and even QV row. An
entire exponent \(h_j\) is represented by a multiple of six plus zero or
one, but partially processed exponents \(k,r\) are relaxed. The last X
in the startup prefix rather than the first X carries o in its third
deletion. All later stage starts and all later root rows have the first
X marked.

The product eq in products.py compares a left expression with every
rotation of a right expression, restarting the right DFA at the start
state from an accepting state exactly once. It requires the right state
to close at the initial split state. Equality after erasing marks
together with different mark locations is tested on all 105 pairs of
marked expressions including the diagonal. Ordinary equality after
erasure is also tested on 70 pairs against the two hole, the combined
VX-run, the XP and the UX deletion forms from the earlier constructions.
No accepting state is reached. The finite calculation applies at all
lengths. For an internal deletion the recovered mark forces the
preceding insertion by reversing its A pair and propagating backward.
Its B record then forces the preceding full-good deletion, since all
preceding rows except a terminal row are ordinary on B. As before this
reconstructs the source, route and position, and proves disjointness
across distinct starts. These checks establish unique large-detour
interiors. Small-detour rows instead have the bounded multiplicities
certified in Appendix~\ref{app:certs}; endpoint cost is
controlled by the weighted ledger.

\subsection{Explicit phase masks for the detour}\label{app:phases}

The initial three operations and the two operations changing PXV to QXU
are the displayed ones in the preceding detour formulas. We now start
immediately after QXU at stage \(j,k\), with \(s=2t-1,\ r=h_j-k\). Let
\((p,q)\) be the aligned concatenation over complete successive pairs
\((a,b)=(h_1,h_2),(h_3,h_4),\ldots\) strictly before \(j\), using the
block \[
  (Q^{a+1}PX^b,\ PX^a Q^{b+1}).
\] When \(j\) is even append the unpaired block \((Q^{a+1},PX^a)\) for
\(a=h_{j-1}\). Likewise let \((A,A^\#)\) use the complete pairs
\((b,a)=(h_{j+1},h_{j+2}),\ldots\) strictly after \(j\), using the block
\[
 (X^b U V^{a+1},\ V^{b+1}X^a U).
\] For nonempty \(A\), let \(A^\flat\) be \(A^\#\) with the final U
replaced by X. For even \(j\) set \(d=h_s\), the unpaired trailing gap.

Define headers \(H,J\) of equal length \(l\) by \[
\begin{array}{c|cc}
 &H&J\\ \hline
 j\ {\rm odd}&X^{g-1}p Q^{k+1}&XQ^{g-2}q P X^k\\
 j\ {\rm even}&X^{g-1}p P X^k&XQ^{g-2}q Q^{k+1}.
\end{array}
\] A subscript \(f\) changes the first header symbol to f.~A subscript
\(P\) changes the second symbol to P. Both may be applied. Let
\(B_0,B_1\) indicate a B swap on cells \([0,l)\) and \([0,l+1)\),
respectively. Let \(A_1,A_2\) indicate A swaps at the root and on
\([l+1,m),[l+2,m)\), respectively. A bare A or B means just the root.
All indices use the original fixed cut.

\subsubsection{Odd stage}\label{odd-stage}

Put \(I=V^r A\). If \(r=0\) and \(A\) is nonempty, use \[
 H X U I \xrightarrow{B_0} J_f P U I \xrightarrow{A_2} J P X A^\flat.
\] This is the next stage. Otherwise set \(T=X^r\) for empty A, or
\(T=X^{r-1} U A^\flat\) for nonempty A. Use \[
 H X U I \xrightarrow{B_0} J_f P U I \xrightarrow{A_1} J Q V T
       \xrightarrow{B_1} H_{fP} P U T.
\] If \(T\ne\epsilon\), write \(T^U\) for replacement of its final X by
U and continue \[
 \xrightarrow{A} H_P P U T^U \xrightarrow{B} H_f P U T^U
        \xrightarrow{A_2} H P X I.
\] This is the next \(k\). If \(T=\epsilon\), this is \(j=s,r=0\).
Continue instead \[
 \xrightarrow{A_1} H_P Q V \xrightarrow{B} H_f Q V
           \xrightarrow{A_1} H P X.
\] This is the terminal deletion.

\subsubsection{Even stage}\label{even-stage}

Put \(I=V^r A X^{d+1}\) and \(I^U=V^r A X^d U\). Use \[
 J X U I \xrightarrow{B_0} H_{fP} P U I
   \xrightarrow{A} H_P P U I^U \xrightarrow{B} H_f P U I^U.
\] If \(r=0\) apply \(A_2\) to reach \(H P X A^\# V^{d+1}\), which
starts the next stage. Otherwise put \(T=X^{r-1}U A^\# V^{d+1}\) and use
\[
  \xrightarrow{A_1} H Q V T \xrightarrow{B_1} J_f P U T
        \xrightarrow{A_2} J P X I .
\] This advances \(k\) by one.

\section{Finite-state certificates and reproducibility}\label{app:certs}
This appendix specifies a computer-assisted part of the proof. A query of emptiness means a finite graph reachability search with a precisely defined accepting set. Reaching no accepting state is not a finite-length extrapolation: an accepted word of any length would give a finite path in this same finite graph. The original source tables, executable verifiers and their output logs are included unchanged in the accompanying evidence bundle. All scripts should be run with assertions enabled. The independent reimplementations have distinct automaton parsers and physical scanners, not merely a repetition of the producer's output.

\subsection{Local mask verification}
For each simultaneous B (A) action in the route tables, equations~\eqref{eq:B} and~\eqref{eq:A} depend only on a cell and its preceding (following) neighbor. The finite run proof reads each column as a tuple of corresponding tokens in successive rows, together with a zone giving the swap mask. A regular expression of aligned columns has computable first and last column sets, nullability, and adjacent column-pair set: include the adjacent pairs within each factor, add last-to-first possibilities when factors concatenate, and for repetition add last-to-first of the repeated body. Close the word using last-to-first of the whole expression. This exhausts every local pair, including the seam and empty-exponent boundaries. Applying the mask equations to these pairs proves the identities at unbounded lengths. In \texttt{phase.py} the detour startup uses zones for $g-3$ initial cells, single cells at $g-3,g-2,g-1,g$, and the suffix. The other cases use the root, remaining header, first and second bridge cells, and suffix; the masks are explicitly those of Appendix~\ref{app:phases}. There are 664 checks of pairs of increments, all passing: startup 96, microstep 12, odd-next 162, odd-change 46, odd-end 84, even-next 156, even-change 108. The five arrow lifts in Section~\ref{sec:arrows} have 84 local checks (21,11,11,20,21). These checks verify swap equations rather than just equality of record cardinalities. Physical starting colors then follow from the swaps on the original labels.

\subsection{The complete insertion-language cover}
Below the regular expressions use machine syntax: \texttt{*} is Kleene star, vertical bars are alternatives, and an empty alternative is the empty string. The 19 expressions, numbered from zero, are the exact inputs of \texttt{joint.py}. The first four cover SMMS and holes, the fifth high transfers, the next eleven cover both detour sizes, and the final three are the new arrows. The large-detour insertion expressions are included in the versions with their initial fixed powers reduced by two. They are overlanguages of physical route insertions, so emptiness on them is sufficient; no equality with all exact route insertions is claimed.
\begin{lstlisting}
 0 f(PX*QQ*)*QVVV*(X*UVV*)*
 1 fX(X*QQ*P)*XX*(UVV*X*)*X
 2 f(QQ*PX*)*QQQ*(V|VVV*X*U(VV*X*U)*)
 3 (QQ*PX*)*(rV|Qs)(X*UVV*)*X*
 4 f(QQ*PX*)*QQQ*VVV*(X*UVV*)*
 5 XXX*fQVVV*(X*UVV*)*
 6 XX*UfPUVV*(X*UVV*)*
 7 VVV*fPU(X*UVV*)*X*U
 8 XXXX*(QQ*PX*)*Q*(PfO|OfU)V*(X*UVV*)*
 9 XQQQ*(PX*QQ*)*PX*Q*(PfO|OfU)V*(X*UVV*)*X*X
10 fQQQ*(PX*QQ*)*PX*PUV*(X*UVV*)*
11 fPXX*(QQ*PX*)*QQ*PU((X*UVV*)*X*X|)
12 fXXX*(QQ*PX*)*(QQ*PU(X*UVV*)*X*U|QQQ*V)
13 fPXX*(QQ*PX*)*QQ*PX*PUV*(X*UVV*)*X*X
14 fXXX*(QQ*PX*)*QQ*PX*PUV*(X*UVV*)*X*U
15 fQQQ*(PX*QQ*)*PX*QQ*PUX*UVV*(X*UVV*)*
16 f((Q|PX*Q)*Q|)(V(V|VX*U)*|)
17 r(Q|PX*Q)*QV(V|VX*U)*VX*
18 sX*Q(Q|PX*Q)*QV(V|VX*U)*
\end{lstlisting}
The mixed product recognizes the existence of a physical effective matching using both edge types. Construct a DFA for each expression by Thompson construction and subset determinization. Fix the left expression at its written origin. To admit any cyclic offset of the right expression, start its machine in any state, allow a restart to its start state at an accepting state, and require a closed walk to its initial split state with exactly one fault. This contains all cyclic rotations of each represented word; any overinclusion is safe for an emptiness test.

For source token $(a,b)$ and target token $(c,e)$, let $d$ be the target-minus-source first trit at the current cell, $h$ the bit recording an effective B-edge from the previous cell. Translate the source triple to $(0,a,j)$, target to $(d,y,k)$, where
\[
 j=a+b,\qquad y=d+c,\qquad k=y+e\pmod3.
\]
Reject $h=1,d=0$. If $d\ne0$ and $h=0$, a strict A swap is forced; require $a=d,y=0$ and set new pending bit zero. Otherwise, when $y=a$ no new swap is needed and the pending bit is zero. In the remaining case a B-swap is forced; require $a=k,y=j$ and set the pending bit one. Update $d\leftarrow k-j$, and accumulate a two-bit flag for A/B usage. These equations implement the unchanged/displaced trits directly, including the incoming and outgoing seam contribution. All physical effective matches obey this transition rule; the independently written direct-mask scanner supplies a second check.

The full product state is the two DFA states, $d$, $h$, used-edge flag, accumulated source increment sum modulo three, and right fault count capped at one. Enumerate all permitted initial seam differences and incoming pending bits. Accept only if the left DFA is final, the right state has returned to its split, $d,h$ match the initial seam values, the increment sum is zero, the right fault count is one, and both flags have occurred. These are finite state components. Every actual mixed conflict of covered words maps to an accepting walk. The 190 unordered products (including self-pairs) have empty accepting sets, as checked by \texttt{joint.py} and the independently parsed \texttt{direct.py}. The separate audit splits the fourth expression into its two fault branches and obtains 210 empty unordered products; a deliberately unsafe expression is accepted by the negative control. The finite trit mask controls independently include all effective and ineffective swaps at the seam. Thus the product proves the precise mixed-conflict exclusion required by Lemma~\ref{lem:hall}, not exclusion of pure aligned swaps, which are handled by the matching itself.

\subsection{Deletion-role cover and multiplicities}
For ordinary rows of the two detour types, use marker \texttt{o} in place of the X at the preceding insertion's fault index. The following is the exact small-detour cover, indexed in order of its fourteen roles. The large cover is obtained by adding two to the fixed initial run representing the large gap (the exact generation is \texttt{pieces(small=False)}). The rest of the exponent constraints and every role are unchanged. An entire original gap is represented by repetitions of six plus zero or one; processed and remaining partial powers can be relaxed. The regular covers contain every actual stage row; the finite checks do not assume that every overlanguage word is a physical row.
\begin{lstlisting}
 0 X(XXXXXX)*(|X)UoQVV(VVVVVV)*(|V)((XXXXXX)*(|X)UV(VVVVVV)*(|V))*
 1 VV(VVVVVV)*(|V)oQV((XXXXXX)*(|X)UV(VVVVVV)*(|V))*(XXXXXX)*(|X)U
 2 XX(XXXXXX)*(|X)oPXV(VVVVVV)*(|V)((XXXXXX)*(|X)UV(VVVVVV)*(|V))*
 3 oXX(XXXXXX)*(|X)QQ*PXVV*((XXXXXX)*(|X)UV(VVVVVV)*(|V))*
 4 oXX(XXXXXX)*(|X)(Q(QQQQQQ)*(|Q)P(XXXXXX)*(|X))(Q(QQQQQQ)*(|Q)P(XXXXXX)*(|X))*Q*PXVV*((XXXXXX)*(|X)UV(VVVVVV)*(|V))*
 5 oQQ(QQQQQQ)*(|Q)(P(XXXXXX)*(|X)Q(QQQQQQ)*(|Q))*P(XXXXXX)*(|X)Q*PXVV*((XXXXXX)*(|X)UV(VVVVVV)*(|V))*(XXXXXX)*(|X)X
 6 XXX(XXXXXX)*(|X)(Q(QQQQQQ)*(|Q)P(XXXXXX)*(|X))*Q*OoOV*((XXXXXX)*(|X)UV(VVVVVV)*(|V))*
 7 XXX(XXXXXX)*(|X)(Q(QQQQQQ)*(|Q)P(XXXXXX)*(|X))*Q*QoUV*((XXXXXX)*(|X)UV(VVVVVV)*(|V))*
 8 XQQ(QQQQQQ)*(|Q)(P(XXXXXX)*(|X)Q(QQQQQQ)*(|Q))*P(XXXXXX)*(|X)Q*OoOV*((XXXXXX)*(|X)UV(VVVVVV)*(|V))*(XXXXXX)*(|X)X
 9 XQQ(QQQQQQ)*(|Q)(P(XXXXXX)*(|X)Q(QQQQQQ)*(|Q))*P(XXXXXX)*(|X)Q*QoUV*((XXXXXX)*(|X)UV(VVVVVV)*(|V))*(XXXXXX)*(|X)X
10 oQQ(QQQQQQ)*(|Q)(P(XXXXXX)*(|X)Q(QQQQQQ)*(|Q))*PX*QV(X*(UV(VVVVVV)*(|V)(XXXXXX)*(|X))*X|)
11 oPX(XXXXXX)*(|X)(Q(QQQQQQ)*(|Q)P(XXXXXX)*(|X))*(QQ*PUX*(UV(VVVVVV)*(|V)(XXXXXX)*(|X))*U|QQQ*V)
12 oPX(XXXXXX)*(|X)(Q(QQQQQQ)*(|Q)P(XXXXXX)*(|X))*Q(QQQQQQ)*(|Q)PX*PUV*((XXXXXX)*(|X)UV(VVVVVV)*(|V))*(XXXXXX)*(|X)U
13 oXX(XXXXXX)*(|X)(Q(QQQQQQ)*(|Q)P(XXXXXX)*(|X))*Q(QQQQQQ)*(|Q)PX*QVX*UV(VVVVVV)*(|V)((XXXXXX)*(|X)UV(VVVVVV)*(|V))*
\end{lstlisting}
For completely unambiguous reproducibility, the archived \texttt{products.py} generates the fourteen large expressions directly rather than relying on informal run-length editing. Its other five baseline ordinary covers are:
\begin{lstlisting}
0 PU(X*UVV*)*X*(QQ*PX*)*
1 QVVV*(X*UVV*)*X*(QQ*PX*)*QQ*
2 VXX*(QQ*PX*)(QQ*PX*)*X(UVV*X*)*UV*
3 XP(X*QQ*P)*XX*(UVV*X*)*X
4 XX(X*QQ*P)*XX*(UVV*X*)*U
\end{lstlisting}
The three additional arrow outgoing covers are exactly~\eqref{eq:out}. Large ordinary rows are covered by 105 unequal-marker pair comparisons and 70 previously defined baseline cross comparisons. A marked cyclic equality test scans the same letters after erasing marks; the second machine starts at a chosen split state and restarts exactly once at an accepting state, then returns to the chosen split. Tracking a bit that records unequal marked positions distinguishes equal erasures with different physical fault origins. If unequal-mark equality is impossible, an equal physical row fixes the fault location; reverse the A correction at that location and use unique ordinary B-lifting to recover the previous good row. Recursion recovers a unique source and stage, so the large ordinary multiplicity is one.

For the new assembly, the three arrow outgoing languages are compared cyclically with the two hole-deletion types and the 28 detour types. The fourteen small types are also compared with all five baseline types and all fourteen large types. All $3\cdot30+14\cdot19=356$ comparisons are empty after marker erasure. Additional baseline exclusion comparisons (70) are included in the direct check. Thus the required disjointness applies to ordinary physical words and includes any coincident cyclic cut.

For each small type we must also control repeated occurrences within a single type. At a fixed marked type, the deleted row has at most one syntactic parse after marker erasure, and at most one cyclic origin. To verify the first property, construct a Thompson graph with distinct branches for skip or traverse/continue of each star. Fold epsilon paths into labelled transitions with multiplicity; each repeated body is nonnullable. Add an end marker. The product of two accepting walks on identical letters remembers whether their transitions ever differed, including epsilon branches; it has no accepting walk with this difference flag. To verify the second property use two ordinary DFAs, requiring the second restart at an accepting state after a nonempty prefix and before at least one further letter, and return to the initial split state. Acceptance would certify two different cyclic cuts. Each of the fourteen corresponding products is empty.

The unique parse together with the role fixes the source and stage. The initial long run fixes $g$ (with the stated offset); preceding complete alternating blocks give the earlier $h_i$'s, and following blocks give the later $h_i$'s. At a processed gap, the Q or X run determines $k$ and the remaining V run determines $r$; $h_j=k+r$. In QV return rows the intervening X run has length $r-1$ before the following U, or $r$ in the terminal stage. An internal terminal U can replace the final X. At the final special case $r=0$. The block count determines the stage parity and index. These explicit offsets are in Appendix~\ref{app:phases}. The recovered physical cut fixes the original root position; color translation equivariance fixes the starting color from the actual trits. Consequently a physical word occurs at most once in each small role, even allowing repeats within one path. The only nonempty distinct-role intersections occur at $(4,5),(6,8),(7,9),(10,13)$, a disjoint matching on the role labels. The total small-row multiplicity is therefore at most two, as used in Section~\ref{sec:capacity}.

\subsection{Exact evidence and finite falsification controls}
The archived primary package is \texttt{A2\_Ternary\_Mathematical\_Proof\_and\_Computations.zip}. Its original route source and its audit additions are separately covered by \texttt{MANIFEST.sha256} and \texttt{AUDIT.sha256}. The companion independent package reconstructs the physical lifts, vector weights, cyclic products, marker ambiguity and support directly. The additional support and native-audit packages bind the earlier candidate bytes and independently reconcile the final mathematical construction. The accompanying reproducibility supplement contains the primary mathematical computation and independent ternary, support, native-lift and path-control archives, the full cyclic formal source and its fresh replay receipt, and separate all-alphabet path, finite cyclic sandwich, two-site and binary Lean companions. Administrative metadata has been sanitized for release; the mathematical source, expected logs and recorded theorem checks are preserved. The top-level SHA-256 manifest identifies the release archive bytes and the provenance record distinguishes these from the original internal packages. No external service or proprietary solver is required for the finite products.

From the extracted primary directory, the following commands reproduce the all-length finite checks (Python 3.11 or later, assertions enabled):
\begin{lstlisting}
sha256sum -c MANIFEST.sha256
sha256sum -c AUDIT.sha256
python3 -B phase.py | cmp - phase.txt
python3 -B arrows.py | cmp - arrows.txt
python3 -B joint.py | cmp - joint.txt
python3 -B direct.py | cmp - direct.txt
python3 -B products.py | cmp - products.txt
python3 -B cross.py | cmp - cross.txt
python3 -B mask_audit.py | cmp - audit.txt
\end{lstlisting}
The exact local mask and language checks establish the unbounded obligations. Supplemental falsification runs check finite labelled routes, integer row/column sums, rank and native safety; one may reproduce the documented larger controls separately:
\begin{lstlisting}
python3 -B check.py 14 | cmp - checked.txt
python3 -B short.py 14 | cmp - short.txt
python3 -B detour.py 15 | cmp - detour.txt
python3 -B boxes.py 21 | cmp - boxes.txt
python3 -B assembly.py 14 | cmp - assembly.txt
python3 -B -c 'from assembly import checkone;checkone(14,False)' | cmp - m14.txt
python3 -B partitioned.py 15 4 | cmp - m15.txt
python3 -B tables.py | cmp - literal.in
g++ -std=c++17 -O3 literal.cpp -o literal
./literal 8 < literal.in | cmp - literal.txt
\end{lstlisting}
The literal C++ test bypasses fractional assignment entirely at these lengths: retain the covered supported words, extract integral matchings, and test every selected word against every legal simultaneous physical matching mask. It verifies all balanced binary deficits and all other record counts through $C_{16}$. The final tested size and mask count are 1,679,613 and 2,207, respectively (3,706,905,891 literal applications). The direct integer weighted assembly tests physical record sums and nonnegative capacities through $m=15$. The independent weighted reconstruction and separate exact support reconciliation give independent checks; neither is an external human review. For a finite small case, the total formula has the following values:
\begin{center}\begin{tabular}{r|rrrrrrr}\toprule
$2m$ &4&6&8&10&12&14&16\\\midrule
$D_3(2m)$&33&213&1293&7773&46653&279933&1679613\\\bottomrule
\end{tabular}\end{center}
The complete ternary proof depends on the route and finite-state results in this appendix, not on the finite test horizon. The AllQ sandwich is a separate earlier Lean-verified companion result, not a dependency of the ternary theorem, and its mathematical proof is included in the main text. The accompanying machine checks and adversarial mathematical audits are not independent human peer review.

\subsection{Formal theorem checks and independent replay}\label{app:lean}
The cyclic formalization uses labelled sites \texttt{Fin m} $\times$ \texttt{Bool} bijective with $\{0,\ldots,2m-1\}$ (including cyclic successor wrap), ternary letters \texttt{Fin 3}, and adjacent mate involutions. The detecting predicate requires duplicate-free lists excluding native conflicts; the coefficient uses guarded six-term convolution. Both headline declarations prove attainment and the universal upper bound for $m\ge2$. The separate ternary $m=1$ convention is checked in \texttt{TwoSite.lean} as \texttt{A2.DetourRegex.}\allowbreak\texttt{exact\_two\_site\_ternary\_detection}, with the same standard axioms and undiminished coefficient.

The version-pinned public source archive is
\begin{lstlisting}
A2_Cyclic_Ternary_Lean419_Source.zip
SHA256
7d6ca10a8a14e4b38d265d425584758bcaf4186281e88e04ea52ccca018a99db
\end{lstlisting}
It includes the complete import order, source and expected-log digests, exact final declarations and an isolated fresh-build script. The stock Lean version is 4.19.0, commit \texttt{6caaee842e94}; Python 3 is sufficient and no Mathlib or external solver is required. After extracting it to a new directory, run \texttt{lean --version} and then:
\begin{lstlisting}
# Linux/macOS:
python3 replay.py --lean "$(command -v lean)"
# Windows PowerShell:
py -3 replay.py --lean "C:\path\to\lean.exe"
\end{lstlisting}
The cyclic archive also supplies \texttt{replay.ps1}. The complete fresh source-only verification finished on 29 December 2026: 1,105 of 1,105 modules compiled successfully, each with matching pinned object digest and normalized log on the reference Linux build. The recorded build took approximately 6 hours 25 minutes (including one guarded interruption and validated resume of the same clean build tree). The exact terminal receipt is
\begin{lstlisting}
A2_Cyclic_Ternary_Lean419_Replay_Receipt.zip
SHA256
6c2ba2256d2292719bc04f640c88ca271c04e0381af39c73fc6b27d1be219550
\end{lstlisting}
Readers can run its static receipt verification with \texttt{python3 verify\_receipt.py}; the separately pinned source archive provides the independent full compilation. Match source hashes and axiom reports; review platform-dependent output, especially object digests on Windows. The six-module finite cyclic sandwich is in \texttt{A2\_All\_Alphabet\_Cyclic\_Sandwich\_Lean419.zip}. The separate two-site companion \texttt{A2\_Two\_Site\_Lean419.zip} supplies a portable replay helper against the completed cyclic build. Source and expected proof-output bytes are unchanged in this public packaging.

The eight-module path proof passed independent fresh replay. For all $q\ge2,n\ge1$, it verifies literal pointwise swaps, the coefficient via monomial expansion with multiplicities, and the real odd singleton versus virtual even carrier. Its standalone archive is
\begin{lstlisting}
A2_All_Alphabet_Path_Lean419.zip
SHA256
9f9cf57b1762e0b25f1cbbfb9ed9b4a75b858de6f538be5a2b35e5cae500aa07
\end{lstlisting}
Extract separately; run \texttt{verify\_manifest.py} and \texttt{replay.py} with the official Lean executable as documented in the packet. Four path declarations pass with exactly \texttt{[propext, Classical.choice, Quot.sound]}. See the source concordance and each packet's README for exact names, source mapping and replay details. Earlier path literal controls are supplementary.

\end{document}